\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=24mm,vmargin=23mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,indentfirst}
\usepackage{mathrsfs}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}{Conjecture}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\begin{document}
	
\title{The shifted Berezin--Li--Yau inequality on hyperbolic space\thanks{{Research supported by the National Natural Science Foundation of China} (No. 12371110).}}

\author{
	Guowei Dai\thanks{School of Mathematical Sciences,
		Dalian University of Technology, Dalian 116024, P.R. China.
		Email: daiguowei@dlut.edu.cn.}
	\and
	Lan Zhao\thanks{Corresponding author. School of Mathematical Sciences,
		Dalian University of Technology, Dalian 116024, P.R. China.
		Email: zhaolan@mail.dlut.edu.cn.}}

\date{}
\maketitle

\begin{abstract}
We prove the strict Berezin--Li--Yau inequality with the full spectral
shift and the sharp Euclidean constant on every open set of finite
positive volume in real hyperbolic space. This gives an affirmative answer to a conjecture proposed by Laptev in 2023.
\end{abstract}



\section{Introduction}

\paragraph{Background.}Let $\Omega$ be a bounded nonempty open subset of $\mathbb R^d$, $d\geq2$,
and let $|\Omega|$ denote its volume. Consider the Dirichlet eigenvalue
problem for the Laplacian $\Delta=\sum_{i=1}^d\partial_{x_i}^2$ in $\Omega$:
\begin{equation}\label{equ:laplace}
	 \begin{cases}
		-\Delta u=\lambda u &\text{in }\Omega,\\
		u=0 &\text{on }\partial\Omega.
	\end{cases}
\end{equation}
It is well known that the spectrum of \eqref{equ:laplace} is discrete. We write the eigenvalues in nondecreasing order,
repeating each according to its multiplicity,
\[
 0<\lambda_1(\Omega)\leq\lambda_2(\Omega)\leq\cdots
 \leq\lambda_j(\Omega)\leq\cdots,\qquad \lambda_j(\Omega)\to\infty.
\]
For $\lambda\in\mathbb R$, let
\[
 N_\Omega(\lambda)=\#\{j\geq1:\lambda_j(\Omega)\leq\lambda\}.
\]
Weyl's law \cite{Weyl} gives
\[
 N_\Omega(\lambda)=C_d|\Omega|\lambda^{d/2}+o(\lambda^{d/2})
 \quad\text{as }\lambda\to\infty.
\]
Here $C_d=\omega_d/\left(2\pi\right)^d$ is the so-called Weyl constant, and $\omega_d$ is the volume of the Euclidean unit ball, given by
\[
\omega_d=\frac{\pi^{d/2}}{\Gamma\left(d/2+1\right)}.
\]

In 1961, P\'olya \cite{Polya} conjectured that the leading term in Weyl's
law bounds the counting function from above at every positive energy,
\[
 N_\Omega(\lambda)\leq C_d|\Omega|\lambda^{d/2},
 \qquad \lambda>0.
\]
Equivalently, each Dirichlet eigenvalue should satisfy
\[
 \lambda_j(\Omega)\geq 4\pi^2
 \left(\frac{j}{\omega_d|\Omega|}\right)^{2/d},\qquad j\geq1.
\]
This is the famous P\'olya conjecture. P\'olya proved the Dirichlet inequality for planar domains that tile the plane. These are domains such that $\mathbb{R}^2$ can be covered, up to a set of measure zero, by a disjoint union of isometric copies of $\Omega$. For the history of P\'olya's conjecture and some of the main
developments, we refer the reader to
\cite{FLPS,FLPS2025,HW,JL,Kellner,Laptev1997,Polya,TW}
and the references therein. In addition to the developments above, the study of averages or sums of eigenvalues has also become a line of research. Integrating the counting function leads to a bound that holds for every
bounded open set. Indeed, the first Riesz mean satisfies
\[
 R_\Omega(\lambda):=\sum_{j\geq1}(\lambda-\lambda_j(\Omega))_+
 =\int_0^\lambda N_\Omega(t)\,\mathrm dt,\qquad \lambda>0,
\]
where $x_+=\max\{x,0\}$. Integrating the conjectured bound, we get
\[
R_\Omega(\lambda)\leq L^{\mathrm{cl}}_{1,d}|\Omega|\lambda^{1+d/2},
\]
where
$$
L^{\mathrm{cl}}_{1,d}:=\frac{2C_d}{d+2}
=\frac{1}{(4\pi)^{d/2}\Gamma(d/2+2)}.
$$
Berezin \cite{Berezin} established this inequality in 1972.
In 1983, Li and Yau \cite{LY} proved the corresponding lower bound
for sums of Dirichlet eigenvalues,
\[
 \sum_{j=1}^m\lambda_j(\Omega)\geq
 \frac{d}{d+2}\,4\pi^2
 \left(\frac{m}{\omega_d|\Omega|}\right)^{2/d}m,\qquad m\geq1.
\]
Thus the lower bound predicted by P\'olya for individual eigenvalues
holds in an averaged form. Moreover, the factor $d/(d+2)$ is sharp by Weyl's law.

\paragraph{Main results.}We consider the corresponding problem in real hyperbolic space
$\mathbb H^d_\kappa$ of sectional curvature $-\kappa^2$, $\kappa>0$.
The bottom of the spectrum of $-\Delta_g$ on the whole space is
$\rho_{d,\kappa}^2$, where
\[
 \rho_{d,\kappa}=\frac{(d-1)\kappa}{2}.
\]
For an open set $\Omega\subset\mathbb H^d_\kappa$ of finite positive
volume $V=\operatorname{Vol}_\kappa(\Omega)$, we retain the notation
$N_\Omega$ and $R_\Omega$ for the Dirichlet
Laplacian associated with $g$. By \cite{ILW}, the spectrum of the Dirichlet Laplacian $-\Delta_g$ on $\Omega$ is discrete. We denote its eigenvalues, counted with multiplicity, by
\[
\rho_{d,\kappa}^2<\lambda_1(\Omega)
\leq\lambda_2(\Omega)\leq\cdots\to+\infty.
\]
In 2023, Laptev \cite{Laptev}
formulated two conjectures for the shifted Dirichlet spectrum. We state them below in our notation, with curvature scaled from $-1$
to $-\kappa^2$. 

\begin{conjecture}[Shifted P\'olya inequality; Laptev]
	Let $\Omega\subset\mathbb H^d_\kappa$ be a nonempty open set of finite
	volume, where $d\ge2$. For every $s>0$,
	\begin{equation}
		N_\Omega(\rho_{d,\kappa}^2+s^2)
		\le C_d\operatorname{Vol}_\kappa(\Omega)s^d.
	\end{equation}
\end{conjecture}

\begin{conjecture}[Shifted Berezin--Li--Yau inequality; Laptev]
	Under the same assumptions, for every $s>0$,
	\begin{equation}
		R_\Omega(\rho_{d,\kappa}^2+s^2)
		\le L^{\mathrm{cl}}_{1,d}\operatorname{Vol}_\kappa(\Omega)s^{d+2}.
	\end{equation}
	Equivalently, for every $m\in\mathbb N$,
	\[
	\sum_{j=1}^m\lambda_j(\Omega)
	\ge\rho_{d,\kappa}^2m+
	\frac{d}{d+2}\,4\pi^2
	\left(\frac{m}{\omega_d\operatorname{Vol}_\kappa(\Omega)}\right)^{2/d}m.
	\]
\end{conjecture}

Ilyin, Laptev, and Weinmann studied shifted spectral estimates in \cite{ILW} and revived the first conjecture. Their work provides an important foundation for the problems considered here. Recently, we proved both conjectures for geodesic balls
in every dimension \cite{DZ}. Moreover, for general open sets of finite volume, we
obtained the Berezin--Li--Yau inequality with the full shift in
dimensions two and three and a smaller shift in higher dimensions. In the present paper, we give a complete affirmative answer to
Conjecture~2 of Laptev in every dimension
$d\geq2$. This is the following theorem.

\begin{theorem}\label{thm:main}
Let $d\ge2$ and let $\Omega\subset\mathbb H^d_\kappa$ be open with
$0<V=\operatorname{Vol}_\kappa(\Omega)<\infty$. For every $s>0$,
\begin{equation}\label{eq:riesz}
 R_\Omega(\rho_{d,\kappa}^2+s^2)<L^{\mathrm{cl}}_{1,d}V s^{d+2}.
\end{equation}
Consequently, for every integer $m\ge1$,
\begin{equation}\label{eq:sum}
 \sum_{j=1}^m\lambda_j(\Omega)>
 \rho_{d,\kappa}^2m+\frac{d}{d+2}\,4\pi^2
 \left(\frac{m}{\omega_d V}\right)^{2/d}m .
\end{equation}
Both the leading coefficient and the shift are optimal.
\end{theorem}

As a consequence of Theorem~\ref{thm:main}, we also obtain
sharp bounds for Riesz means of arbitrary order $\gamma>1$,
with the corresponding Euclidean semiclassical constants and
the full spectral shift. This result is stated in
Corollary~\ref{cor:higher} below.

\paragraph{Difficulties and ideas.}
The main difficulty in proving Theorem~\ref{thm:main} is to
retain both the sharp Euclidean constant and the full spectral
shift in arbitrary dimensions. In our previous work \cite{DZ},
the proof of P\'olya's conjecture for geodesic balls relied
essentially on rotational symmetry and separation of variables,
which are generally unavailable for arbitrary domains.
For general domains, the approach based on the Fourier--Helgason
transform and the spectral resolution of the hyperbolic Laplacian
leads to an estimate involving the hyperbolic Plancherel density.
In dimensions $d\geq4$, this density exceeds
its Euclidean counterpart at high frequencies after subtracting
the spectral bottom. Thus, the resulting trace estimate cannot
yield the conjectured inequality with the full spectral shift.

To overcome this difficulty, we work in the upper half space
model of hyperbolic space and take the Fourier transform only
in the horizontal variables. After passing to logarithmic coordinates in the vertical variable, we conjugate the Laplacian by the square root of the volume density. This separates the spectral shift from the remaining terms in the quadratic form. A further translation removes the dependence
of the potential on the Fourier variable. One difficulty here
is that the transformed functions need not form an orthonormal
family for each fixed Fourier variable. We overcome this by
applying Bessel's inequality to the original orthonormal family
and integrating with respect to the logarithmic radial variable
in Fourier space. This allows us to reduce the problem to
estimating the sum of the positive eigenvalues of a weighted
differential operator on the real line, with all dependence
on the domain entering only through its volume.

The remaining difficulty is to estimate this sum without
losing the sharp constant. The key observation is that a
translation depending on the spectral parameter allows us
to combine the exponential potential and the weight in the underlying Hilbert space
into a scalar multiple of a fixed weight.
Using this observation, we compare the positive eigenvalues
of the weighted differential operator individually with
suitable powers of the eigenvalues of a positive compact
operator. The Kato--Seiler--Simon inequality then reduces
the desired trace estimate to the evaluation of two
one-dimensional integrals. These integrals combine to give
precisely the Euclidean semiclassical constant
$L^{\mathrm{cl}}_{1,d}$, while retaining the full spectral
shift $\rho_{d,\kappa}^2$.

\paragraph{The organization of the paper.} The paper is organized as follows.
Section~\ref{sec:prelim} gives preliminaries and notation. 
Section~\ref{sec:thm:main} proves Theorem~\ref{thm:main}.

\section{Preliminaries and notation}\label{sec:prelim}
In this section, we collect some preliminaries and notation. Since these are classical results with extensive literature available, we present them only briefly.

\paragraph{Notation.}
For a Hilbert space $H$, we denote its inner product and norm
by $\langle\cdot,\cdot\rangle_H$ and $\|\cdot\|_H$, respectively.
All inner products are taken to be linear in the first argument.
We omit the subscript when the underlying space is clear from
the context. In particular, $\|\cdot\|_q$ denotes the usual norm
in $L^q(\mathbb R^m)$ with respect to Lebesgue measure, and
$\langle\cdot,\cdot\rangle$ denotes the usual inner product
in $L^2(\mathbb R^m)$ when working in this space.
With $n=d-1$, consider the weighted Hilbert space
$\mathcal H=L^2(\mathbb R,e^{-n\tau}\,\mathrm d\tau)$.
We write $\langle\cdot,\cdot\rangle_{\mathcal H}$ and
$\|\cdot\|_{\mathcal H}$ for its inner product and norm,
respectively. We denote the Schatten $q$-norm of an operator
by $\|\cdot\|_{\mathfrak S_q}$.

\paragraph{Bessel's inequality.}
If $(u_j)$ is an orthonormal family in a Hilbert space $H$, then
for every $h\in H$, we have \cite[Section~1.2]{Teschl}
\[
 \sum_j|\langle u_j,h\rangle_H|^2\leq\|h\|_H^2.
\]

\paragraph{Fourier transforms.}
For $f\in L^1(\mathbb R^m)\cap L^2(\mathbb R^m)$, we use the convention
\[
\widehat f(\xi)=(2\pi)^{-m/2}
\int_{\mathbb R^m}e^{-\mathrm i x\cdot\xi}f(x)\,\mathrm dx.
\]
By Plancherel's theorem \cite[Section~7.1]{Teschl}, the Fourier
transform extends uniquely to a unitary operator on
$L^2(\mathbb R^m)$. More precisely, for any
$f,g\in L^2(\mathbb R^m)$, we have
\[
\int_{\mathbb R^m}f(x)\overline{g(x)}\,\mathrm dx
=\int_{\mathbb R^m}\widehat f(\xi)
\overline{\widehat g(\xi)}\,\mathrm d\xi.
\]
In particular,
\[
\int_{\mathbb R^m}|f(x)|^2\,\mathrm dx
=\int_{\mathbb R^m}|\widehat f(\xi)|^2\,\mathrm d\xi.
\]
Moreover, for $f\in H^1(\mathbb R^m)$, we have
\[
\widehat{\nabla f}(\xi)=\mathrm i\xi\widehat f(\xi),
\qquad
\int_{\mathbb R^m}|\nabla f(x)|^2\,\mathrm dx
=\int_{\mathbb R^m}|\xi|^2|\widehat f(\xi)|^2\,\mathrm d\xi.
\]
For a function $f=f(x,t)$, we denote by $\widehat f(\xi,t)$
its Fourier transform with respect to $x$ alone. If
$f\in C_c^\infty(\mathbb R^m\times\mathbb R)$, then $\widehat{\partial_t f}(\xi,t)=\partial_t\widehat f(\xi,t)$. Consequently, for every fixed $t\in\mathbb R$,
\[
\int_{\mathbb R^m}|\partial_t f(x,t)|^2\,\mathrm dx
=\int_{\mathbb R^m}|\partial_t\widehat f(\xi,t)|^2\,\mathrm d\xi.
\]
For a function $w$ of $t$ alone, we denote its Fourier transform
by $\widehat w(\eta)$.

\paragraph{Spectral projections and positive parts.}
For a self-adjoint operator $B$ bounded above, let $E_B$ be its
spectral measure and write $\mathbf 1_I(B)=E_B(I)$ for the spectral
projection onto a Borel set $I$. The positive part
$$
B_+=\int_{\mathbb R}\max\{\lambda,0\}\,\mathrm dE_B(\lambda)
$$
is bounded. If $b$ is the quadratic form associated with $B$, then
\[
 b[v]\leq\langle B_+v,v\rangle
 \qquad \text{for}\quad v\in\operatorname{Dom}(b).
\]
Moreover, $\operatorname{Ran}\mathbf 1_{[z,\infty)}(B)$ lies in
$\operatorname{Dom}(B)$ and $b[v]\geq z\|v\|^2$ on this subspace
\cite[Chapter~3]{Teschl}.

\paragraph{Trace class and Hilbert--Schmidt operators.}
Let $H$ be a separable Hilbert space and let $(e_j)$ be an
orthonormal basis of $H$. For a bounded nonnegative operator
$T$ on $H$, its trace is defined by
\[
\operatorname{Tr}(T)=\sum_j\langle Te_j,e_j\rangle,
\]
which is independent of the choice of the orthonormal basis
and may be infinite.

For a compact operator $A$ on $H$ and $1\leq q<\infty$,
the Schatten class $\mathfrak S_q$ consists of all such
operators satisfying
\[
\|A\|_{\mathfrak S_q}
:=\left(\operatorname{Tr}\bigl((A^*A)^{q/2}\bigr)\right)^{1/q}
<\infty.
\]
In particular, $\mathfrak S_1$ and $\mathfrak S_2$ are the
classes of trace class and Hilbert--Schmidt operators,
respectively. These classes satisfy
\[
\mathfrak S_1\subset\mathfrak S_2
\subset\mathfrak S_q\subset\mathcal K(H),
\qquad 2\leq q<\infty,
\]
where $\mathcal K(H)$ denotes the space of compact operators
on $H$. A bounded operator $A$ is Hilbert--Schmidt if and only if
\[
\|A\|_{\mathfrak S_2}^2
=\sum_j\|Ae_j\|^2<\infty.
\]
In this case, $A^*A$ is a nonnegative trace class operator and
\[
\operatorname{Tr}(A^*A)=\|A\|_{\mathfrak S_2}^2.
\]
More generally, if $A\in\mathfrak S_{2p}$ for some $p\geq1$,
then $(A^*A)^p\in\mathfrak S_1$ and
\[
\operatorname{Tr}\bigl((A^*A)^p\bigr)
=\|A\|_{\mathfrak S_{2p}}^{2p}.
\]
For a nonnegative trace class operator $T$, its trace is
the sum of its positive eigenvalues, counted with multiplicity.
For the trace class and Hilbert--Schmidt cases, see \cite[Section~6.3]{Teschl}.

A useful criterion for identifying Hilbert--Schmidt operators
is given in terms of their integral kernels (see \cite[Lemma~6.9]{Teschl}).
If an integral operator $A$ on $L^2(\mathbb R)$ is given by
\[
(Af)(x)=\int_{\mathbb R}k(x,y)f(y)\,\mathrm dy,
\qquad k\in L^2(\mathbb R^2),
\]
then $A\in\mathfrak S_2$ and
\[
\|A\|_{\mathfrak S_2}^2
=\int_{\mathbb R^2}|k(x,y)|^2\,\mathrm dx\,\mathrm dy
\]

Let $D=-\mathrm i\,\frac{\mathrm d}{\mathrm dt}$ with domain
$H^1(\mathbb R)$. For bounded measurable functions $g$ and $h$,
we denote by $h(t)$ the multiplication operator associated with
$h$ and define the Fourier multiplier $g(D)$ by
\[
\widehat{g(D)f}(\eta)=g(\eta)\widehat f(\eta).
\]
If, in addition, $g,h\in L^2(\mathbb R)$, then
\[
\widehat{g(D)h(t)f}(\eta)
=\frac{1}{\sqrt{2\pi}}
\int_{\mathbb R}g(\eta)e^{-\mathrm i t\eta}h(t)f(t)
\,\mathrm dt.
\]
The corresponding integral kernel
\[
k(\eta,t)=\frac{1}{\sqrt{2\pi}}
g(\eta)e^{-\mathrm i t\eta}h(t)
\]
belongs to $L^2(\mathbb R^2)$. Since the Fourier transform
is unitary, the above criterion yields
\[
\|g(D)h(t)\|_{\mathfrak S_2}^2
=\int_{\mathbb R^2}|k(\eta,t)|^2\,\mathrm d\eta\,\mathrm dt
=\frac{1}{2\pi}\|g\|_2^2\|h\|_2^2.
\]

\paragraph{The Kato--Seiler--Simon inequality.}
The preceding Hilbert--Schmidt norm identity admits a
generalization to Schatten norms. More precisely, for
$2\leq q<\infty$ and $g,h\in L^q(\mathbb R)$, the operator
$g(D)h(t)$ extends to an operator in $\mathfrak S_q$,
and the Kato--Seiler--Simon inequality
\cite[Eq.~(31)]{FLLS}, applied to the adjoint, gives
\[
\|g(D)h(t)\|_{\mathfrak S_q}^q
\leq\frac{1}{2\pi}
\int_{\mathbb R}|g(\eta)|^q\,\mathrm d\eta
\int_{\mathbb R}|h(t)|^q\,\mathrm dt.
\]
In particular, equality holds when $q=2$, recovering the
Hilbert--Schmidt norm identity above.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:thm:main}
By scaling, it suffices to prove \eqref{eq:riesz} for $\kappa=1$. Fix $s>0$ and set 
$$
n=d-1\qquad\text{and}\qquad\rho=\rho_{d,1}=\frac{n}{2}.
$$ 
We work in the upper half space model of hyperbolic space
\[
\mathbb H^d=\{(x,y):x=(x_1,x_2,\cdots,x_n)\in\mathbb R^n,\ y>0\},
\]
equipped with the metric
\[
g=\frac{\mathrm dx^2+\mathrm dy^2}{y^2},\qquad \mathrm dx^2:=\sum_{i=1}^n\mathrm dx_i^2.
\]
The advantage of this model is that the metric coefficients
depend only on the vertical variable, which allows us to apply
the Fourier transform in the horizontal variables.
With $y=e^t$, we obtain
\[
g=\mathrm dt^2+e^{-2t}\mathrm dx^2,\qquad
(x,t)\in\mathbb R^n\times\mathbb R.
\]
The corresponding volume element is 
$$
\mathrm d\mu=e^{-nt}\,\mathrm dx\,\mathrm dt.
$$
For $u\in C_c^\infty(\Omega)$ extended by zero, we set 
$$
f(x,t)=e^{-nt/2}u(x,t).
$$
Since $\rho=n/2$, we have
\[
\partial_t u=e^{nt/2}(\partial_t f+\rho f),
\qquad
\nabla_x u=e^{nt/2}\nabla_x f.
\]
Moreover, by integration by parts, we obtain 
\begin{equation}\label{eq:ground}
 \int_\Omega (|\nabla_g u|^2-\rho^2|u|^2)\,\mathrm d\mu
 =\int_{\mathbb R^{n+1}}\bigl(|\partial_t f|^2+
 e^{2t}|\nabla_x f|^2\bigr)\,\mathrm dx\,\mathrm dt .
\end{equation}

We take the Fourier transform of $f$ with respect to $x$ and define
\[
\widehat f(\xi,t)
=\frac{1}{(2\pi)^{n/2}}
\int_{\mathbb R^n}e^{-\mathrm i x\cdot\xi}
f(x,t)\,\mathrm dx.
\]
Since $\widehat{\partial_t f}=\partial_t \widehat f$ and $\widehat{\nabla_x f}=\mathrm i\xi \widehat f$, Plancherel's theorem and \eqref{eq:ground} yield
\[
\begin{aligned}
	\int_\Omega
	\bigl((\rho^2+s^2)|u|^2-|\nabla_g u|^2\bigr)\,\mathrm d\mu
	=\int_{\mathbb R^n}\int_{\mathbb R}
	\bigl((s^2-e^{2t}|\xi|^2)|\widehat f(\xi,t)|^2
	-|\partial_t \widehat f(\xi,t)|^2\bigr)
	\,\mathrm dt\,\mathrm d\xi.
\end{aligned}
\]
We now write the variable \(\xi\) in polar coordinates. Let 
$$
\xi=e^a\theta, 
$$
where $a\in\mathbb R, \theta\in\mathbb S^{n-1}$. Thus we have $\mathrm d\xi=e^{na}\,\mathrm da\,\mathrm d\theta$ and $e^{2t}|\xi|^2=e^{2(t+a)}$. Substituting these identities into the preceding identity, we obtain
\[
\begin{aligned}
	&\int_\Omega
	\bigl((\rho^2+s^2)|u|^2-|\nabla_g u|^2\bigr)
	\,\mathrm d\mu\\
	&=\int_{\mathbb S^{n-1}}\int_{\mathbb R}\int_{\mathbb R}
	\bigl((s^2-e^{2(t+a)})|\widehat f(e^a\theta,t)|^2
	-|\partial_t \widehat f(e^a\theta,t)|^2\bigr)
	e^{na}\,\mathrm dt\,\mathrm da\,\mathrm d\theta.
\end{aligned}
\]
Let $\tau=t+a$. We get
\[
\begin{aligned}
	&\int_\Omega
	\bigl((\rho^2+s^2)|u|^2-|\nabla_g u|^2\bigr)
	\,\mathrm d\mu\\
	&=\int_{\mathbb S^{n-1}}\int_{\mathbb R}\int_{\mathbb R}
	\Bigl((s^2-e^{2\tau})|\widehat f(e^a\theta,\tau-a)|^2-|\partial_t \widehat f(e^a\theta,\tau-a)|^2\Bigr)
	e^{na}\,\mathrm d\tau\,\mathrm da\,\mathrm d\theta.
\end{aligned}
\]
Now, for fixed $a\in\mathbb R$ and $\theta\in\mathbb S^{n-1}$, set $v_{a,\theta}(\tau)=e^{na/2}\widehat f(e^a\theta,\tau-a)$. Then we finally obtain
\[
\begin{aligned}
	\int_\Omega
	\bigl((\rho^2+s^2)|u|^2-|\nabla_g u|^2\bigr)
	\,\mathrm d\mu
	=\int_{\mathbb S^{n-1}}\int_{\mathbb R}
	\left[
		\int_{\mathbb R}
		\bigl((s^2-e^{2\tau})|v_{a,\theta}|^2
		-|v_{a,\theta}'|^2\bigr)\,\mathrm d\tau
		\right]
	\,\mathrm da\,\mathrm d\theta.
\end{aligned}
\]
This suggests that we may consider the quadratic form
\begin{equation}
	b_s[v]:=\int_{\mathbb R}
	\bigl((s^2-e^{2\tau})|v|^2-|v'|^2\bigr)
	\,\mathrm d\tau
\end{equation}
in the underlying Hilbert space
$$
\mathcal H=L^2(\mathbb R,e^{-n\tau}\,\mathrm d\tau).
$$
We thus obtain a useful identity:
\begin{equation}\label{equ:to-quadratic-form}
\begin{aligned}
	\int_\Omega
	\bigl((\rho^2+s^2)|u|^2-|\nabla_g u|^2\bigr)
	\,\mathrm d\mu
	=\int_{\mathbb S^{n-1}}\int_{\mathbb R}
	b_s[v_{a,\theta}]
	\,\mathrm da\,\mathrm d\theta.
\end{aligned}	
\end{equation}

Set
\[
W(\tau):=e^{2\tau}+e^{-n\tau}>1
\]
and take
\[
\mathcal D:=H^1(\mathbb R)\cap L^2(\mathbb R,W(\tau)\,\mathrm d\tau)
\]
as the form domain of $b_s[v]$. The definition of $\mathcal D$ ensures that $v\in\mathcal H$ and that all the terms
in $b_s[v]$ are finite. We can choose $C>0$ sufficiently large so that
$s^2\leq 1/2(e^{2\tau}+Ce^{-n\tau})$ for every
$\tau\in\mathbb R$. This is possible since $e^{n\tau}(2s^2-e^{2\tau})$ is bounded above. Then $C\|v\|_{\mathcal H}^2-b_s[v]$ is equivalent to $\|v'\|_2^2+\|W^{1/2}v\|_2^2$. More precisely, there exist constants $c_1,c_2>0$ such that
for all $v\in\mathcal D$,
\[
c_1\left(\|v'\|_2^2+\|W^{1/2}v\|_2^2\right)
\leq C\|v\|_{\mathcal H}^2-b_s[v]
\leq c_2\left(\|v'\|_2^2+\|W^{1/2}v\|_2^2\right).
\]
Since $\mathcal D$ is complete in the norm
$(\|v'\|_2^2+\|W^{1/2}v\|_2^2)^{1/2}$ and contains
$C_c^\infty(\mathbb R)$, the form $b_s$ is densely defined,
closed and bounded above in $\mathcal H$. Applying Kato's first
representation theorem to $-b_s$
\cite[Chapter~VI, Theorems~2.1 and~2.6]{Kato}, we obtain a unique
self-adjoint operator $-B_s$ associated with $-b_s$.

We define 
$$
T_n(s)=\operatorname{Tr}((B_s)_+),
$$
where $(B_s)_+$ denotes the positive part of $B_s$. Then we have the following lemma.

\begin{lemma}\label{lem:reduction}
	If $T_n(s)<\infty$, then
	\begin{equation}
		R_\Omega(\rho^2+s^2)
		\leq\frac{|\mathbb S^{n-1}|}{(2\pi)^n}VT_n(s).
	\end{equation}
\end{lemma}
\begin{proof}
First we take a finite orthonormal family $(u_j)$ in $L^2(\Omega,\mathrm d\mu)$
with $u_j\in C_c^\infty(\Omega)$. Set
\[
 f_j(x,t)=e^{-nt/2}u_j(x,t),\qquad
 v_{j,a,\theta}(\tau)=e^{na/2}\widehat f_j(e^a\theta,\tau-a).
\]
For fixed $a$ and $\theta$, the partial Fourier transform preserves
compact support in the $t$ variable. Hence
$v_{j,a,\theta}\in C_c^\infty(\mathbb R)\subset\mathcal D$.
Summing \eqref{equ:to-quadratic-form} over $j$ gives
\begin{equation}\label{eq:energy}
	\begin{aligned}
		\sum_j\left(\rho^2+s^2
		-\int_\Omega|\nabla_g u_j|^2\,\mathrm d\mu\right)
		=\int_{\mathbb S^{n-1}}\int_{\mathbb R}
		\sum_j b_s[v_{j,a,\theta}]
		\,\mathrm da\,\mathrm d\theta.
	\end{aligned}
\end{equation}
For any $\phi\in\mathcal H$, let $\psi(\tau)=e^{-n\tau/2}\phi(\tau)$.
Substituting $\tau=t+a$ gives
\begin{equation}\label{eq:pair}
	\begin{aligned}
		\langle v_{j,a,\theta},\phi\rangle_{\mathcal H}
		&=\int_{\mathbb R}\widehat f_j(e^a\theta,t)e^{-nt/2}
		\overline{\psi(t+a)}\,\mathrm dt\\
		&=\frac{1}{(2\pi)^{n/2}}
		\int_{\mathbb R}\int_{\mathbb R^n}
		f_j(x,t)e^{-\mathrm i e^a\theta\cdot x}
		e^{-nt/2}\overline{\psi(t+a)}
		\,\mathrm dx\,\mathrm dt\\
		&=\frac{1}{(2\pi)^{n/2}}
		\int_\Omega u_j(x,t)e^{-\mathrm i e^a\theta\cdot x}
		\overline{\psi(t+a)}\,\mathrm d\mu.
	\end{aligned}
\end{equation}
For fixed $a$ and $\theta$, the functions $v_{j,a,\theta}$ need
not be mutually orthogonal in $\mathcal H$. We therefore use
\eqref{eq:pair} to apply Bessel's inequality to the original
orthonormal family $(u_j)$ in $L^2(\Omega,\mathrm d\mu)$. Let
\[
h_{a,\theta}(x,t)
=e^{\mathrm i e^a\theta\cdot x}\psi(t+a).
\]
For almost every $a\in\mathbb R$, we obtain
\[
\begin{aligned}
	\sum_j|\langle v_{j,a,\theta},\phi\rangle_{\mathcal H}|^2
	=\frac{1}{(2\pi)^n}
	\sum_j\left|\int_\Omega u_j\overline{h_{a,\theta}}
	\,\mathrm d\mu\right|^2
	\leq\frac{1}{(2\pi)^n}
	\int_\Omega|h_{a,\theta}|^2\,\mathrm d\mu
	=\frac{1}{(2\pi)^n}
	\int_\Omega|\psi(t+a)|^2\,\mathrm d\mu.
\end{aligned}
\]
For the middle inequality, we use Bessel's inequality. By Tonelli's theorem and the change of variables $\tau=t+a$,
we have
\[
\begin{aligned}
	\int_{\mathbb R}
	\|h_{a,\theta}\|_{L^2(\Omega,\mathrm d\mu)}^2
	\,\mathrm da
	=\int_\Omega\int_{\mathbb R}
	|\psi(t+a)|^2\,\mathrm da\,\mathrm d\mu
	=V\|\psi\|_2^2
	=V\|\phi\|_{\mathcal H}^2<\infty.
\end{aligned}
\]
Hence $h_{a,\theta}\in L^2(\Omega,\mathrm d\mu)$ for almost
every $a\in\mathbb R$, which justifies the application of
Bessel's inequality. Applying this inequality and integrating
with respect to $a$, we obtain
\begin{equation}\label{eq:bessel}
	\begin{aligned}
		\int_{\mathbb R}\sum_j
		|\langle v_{j,a,\theta},\phi\rangle_{\mathcal H}|^2
		\,\mathrm da
		\leq\frac{1}{(2\pi)^n}
		\int_{\mathbb R}
		\|h_{a,\theta}\|_{L^2(\Omega,\mathrm d\mu)}^2
		\,\mathrm da
		=\frac{V}{(2\pi)^n}\|\phi\|_{\mathcal H}^2.
	\end{aligned}
\end{equation}

Since $T_n(s)<\infty$, the operator $(B_s)_+$ is a positive
trace class operator and hence compact.
Let $\beta_k>0$ be its nonzero eigenvalues, counted with
multiplicity, and let $\phi_k$ be the corresponding orthonormal
eigenfunctions in $\mathcal H$.
By the spectral theorem, these are precisely the positive
eigenvalues of $B_s$ and their corresponding eigenfunctions.
In particular, we have
\[
B_s\phi_k=(B_s)_+\phi_k=\beta_k\phi_k,
\qquad T_n(s)=\sum_k\beta_k.
\]
Moreover, for every $v\in\mathcal D$, we have
\[
b_s[v]\leq\langle(B_s)_+v,v\rangle_{\mathcal H}
=\sum_k\beta_k|\langle v,\phi_k\rangle_{\mathcal H}|^2.
\]
Substituting the above inequality into \eqref{eq:energy}, we obtain
\[
\begin{aligned}
	\sum_j\left(\rho^2+s^2
	-\int_\Omega|\nabla_g u_j|^2\,\mathrm d\mu\right)
	&=\int_{\mathbb S^{n-1}}\int_{\mathbb R}
	\sum_j b_s[v_{j,a,\theta}]
	\,\mathrm da\,\mathrm d\theta\\
	&\leq\int_{\mathbb S^{n-1}}\int_{\mathbb R}
	\sum_j\sum_k\beta_k
	|\langle v_{j,a,\theta},\phi_k\rangle_{\mathcal H}|^2
	\,\mathrm da\,\mathrm d\theta\\
	&=\int_{\mathbb S^{n-1}}\sum_k\beta_k
	\left(\int_{\mathbb R}\sum_j
	|\langle v_{j,a,\theta},\phi_k\rangle_{\mathcal H}|^2
	\,\mathrm da\right)\mathrm d\theta.
\end{aligned}
\]
Since $\|\phi_k\|_{\mathcal H}=1$, it follows from
\eqref{eq:bessel} that
\begin{equation}\label{eq:family-bound}
	\begin{aligned}
		\sum_j\left(\rho^2+s^2
		-\int_\Omega|\nabla_g u_j|^2\,\mathrm d\mu\right)
		\leq\frac{V}{(2\pi)^n}
		\int_{\mathbb S^{n-1}}\sum_k\beta_k\,\mathrm d\theta
		=\frac{|\mathbb S^{n-1}|}{(2\pi)^n}VT_n(s).
	\end{aligned}
\end{equation}
By the density of $C_c^\infty(\Omega)$ in $H_0^1(\Omega)$,
we conclude that \eqref{eq:family-bound} remains valid for such families. By the definition of $R_\Omega(\rho^2+s^2)$, this completes the proof.
\end{proof}
\begin{remark}
	The key feature of Lemma~\ref{lem:reduction} is that the upper bound depends on $\Omega$ only through its volume $V$. The operator $B_s$ is independent
	of $\Omega$ and depends only on the dimension and the spectral
	parameter $s$. Thus, the same spectral problem on the real line
	provides a bound for the Riesz mean for every open set of finite
	volume in hyperbolic space.
\end{remark}

We can now estimate the Riesz mean on $\Omega$ by means of
$T_n(s)$. However, it is difficult to estimate the positive
eigenvalues of $B_s$ directly. We therefore seek to compare
them with those of a compact operator whose Schatten norms
are easier to estimate. This leads us to introduce the
following operator $K_s$. On unweighted $L^2(\mathbb R)$, set
\[
 p=\frac{n+2}{2}=\frac{d+1}{2},\qquad D=-\mathrm i\,\frac{\mathrm d}{\mathrm dt}.
\]
We define the following two operators:
$$
Q_s=(s^2-D^2)_+
$$
and
$$
K_s=W^{-1/2}Q_sW^{-1/2},
$$
where $W(t)=e^{2t}+e^{-nt}$. In the notation of Section~2, we take
\[
g_s(\eta)=(s^2-\eta^2)_+^{1/2},
\qquad h_s(t)=W(t)^{-1/2}.
\]
Since
\[
\|g_s\|_2^2=\int_{-s}^s(s^2-\eta^2)\,\mathrm d\eta
=\frac43s^3
\]
and
\[
\|h_s\|_2^2
\leq\int_{-\infty}^0e^{nt}\,\mathrm dt
+\int_0^\infty e^{-2t}\,\mathrm dt
=\frac1n+\frac12,
\]
we obtain from the Hilbert--Schmidt criterion in Section~2 that
\[
\|Q_s^{1/2}W^{-1/2}\|_{\mathfrak S_2}^2
=\|g_s(D)h_s(t)\|_{\mathfrak S_2}^2
=\frac{1}{2\pi}\|g_s\|_2^2\|h_s\|_2^2<\infty.
\]
Consequently,
\[
K_s=(Q_s^{1/2}W^{-1/2})^*(Q_s^{1/2}W^{-1/2})
\in\mathfrak S_1.
\]
Thus $K_s$ is a nonzero positive trace class operator.

\begin{lemma}
The positive spectrum of $B_s$ is discrete. If $\beta_j$ and $\mu_j$
are the positive eigenvalues of $B_s$ and $K_s$, respectively, in
nonincreasing order, counted with multiplicity, then
\begin{equation}\label{eq:individual}
 \beta_j<\mu_j^p\qquad\text{whenever }\beta_j>0.
\end{equation}
In particular $T_n(s)<\operatorname{Tr}(K_s^p)$.
\end{lemma}
\begin{proof}
Fix $z>0$. For $v\in\mathcal D$ set 
$$
w(t)=v(t+c),
$$
where we choose
$$
c=\frac{\log z}{n+2}.
$$ 
Moreover, let $h=W^{1/2}w$. By direct calculation, we can get
\[
 e^{2(t+c)}+ze^{-n(t+c)}=z^{1/p}W(t).
\]
We introduce the map
\[
J_z:\mathcal D\to L^2(\mathbb R),\qquad
v\mapsto h=W^{1/2}w.
\]
Using the above identity, we see that $J_z$ is well defined,
linear and injective. Indeed, for every $v\in\mathcal D$,
\[
\begin{aligned}
	\|J_zv\|_2^2
	&=\int_{\mathbb R}W(t)|v(t+c)|^2\,\mathrm dt\\
	&=z^{-1/p}\int_{\mathbb R}
	(e^{2\tau}+ze^{-n\tau})|v(\tau)|^2\,\mathrm d\tau\\
	&\leq z^{-1/p}\max\{1,z\}
	\int_{\mathbb R}W(\tau)|v(\tau)|^2\,\mathrm d\tau<\infty.
\end{aligned}
\]
The linearity of $J_z$ is immediate, and its injectivity
follows from the positivity of $W$.

For every nonzero $v\in\mathcal D$, making the change of
variables $\tau=t+c$ and using Plancherel's theorem, we obtain
\begin{equation}\label{eq:strict}
	\begin{aligned}
		b_s[v]-z\|v\|_{\mathcal H}^2
		&=s^2\|v\|_2^2-\|v'\|_2^2
		-\int_{\mathbb R}(e^{2\tau}+ze^{-n\tau})
		|v(\tau)|^2\,\mathrm d\tau\\
		&=s^2\|w\|_2^2-\|w'\|_2^2
		-z^{1/p}\|h\|_2^2\\
		&=\int_{\mathbb R}(s^2-\eta^2)
		|\widehat w(\eta)|^2\,\mathrm d\eta
		-z^{1/p}\|h\|_2^2\\
		&<\int_{\mathbb R}(s^2-\eta^2)_+
		|\widehat w(\eta)|^2\,\mathrm d\eta
		-z^{1/p}\|h\|_2^2\\
		&=\langle Q_sw,w\rangle-z^{1/p}\|h\|_2^2\\
		&=\langle K_sh,h\rangle-z^{1/p}\|h\|_2^2.
	\end{aligned}
\end{equation}
We point out that the above inequality is strict.
Indeed, if equality held, then
\[
\int_{|\eta|>s}(\eta^2-s^2)|\widehat w(\eta)|^2
\,\mathrm d\eta=0,
\]
which implies that $\widehat w(\eta)=0$ for almost every
$\eta$ with $|\eta|>s$.
On the other hand, for $0<\delta<\min\{1,n/2\}$,
the Cauchy--Schwarz inequality gives
\[
\begin{aligned}
	\int_{\mathbb R}e^{\delta|t|}|w(t)|\,\mathrm dt
	&\leq\left(\int_{\mathbb R}
	\frac{e^{2\delta|t|}}{W(t)}\,\mathrm dt\right)^{1/2}
	\|h\|_2
	\leq\left(\frac{1}{2-2\delta}
	+\frac{1}{n-2\delta}\right)^{1/2}\|h\|_2
	<\infty.
\end{aligned}
\]
Since $|e^{-\mathrm i t\zeta}|
=e^{t\operatorname{Im}\zeta}
\leq e^{\delta|t|}$ for $|\operatorname{Im}\zeta|<\delta$, the integral
\[
\widehat w(\zeta)=\frac{1}{\sqrt{2\pi}}
\int_{\mathbb R}e^{-\mathrm i t\zeta}w(t)\,\mathrm dt
\]
converges absolutely for every $\zeta\in\mathbb C$ with
$|\operatorname{Im}\zeta|<\delta$ and defines a holomorphic
extension of $\widehat w$ to this strip. Since $\widehat w$ is continuous and vanishes almost everywhere
on $(s,\infty)$, it vanishes everywhere on this interval.
The identity theorem for analytic functions then implies that
$\widehat w$ vanishes identically. By Plancherel's theorem again, $w=0$ and hence $v=0$, a contradiction.

Since $B_s$ is bounded above, it follows from Section~\ref{sec:prelim} that
\[
\operatorname{Ran}\mathbf1_{[z,\infty)}(B_s)
\subset\operatorname{Dom}(B_s)\subset\mathcal D.
\]
Moreover, on this spectral subspace, the left-hand side
of \eqref{eq:strict} is nonnegative. Let
\[
M_z:=\operatorname{Ran}\mathbf1_{[z,\infty)}(B_s).
\]
By \eqref{eq:strict}, for every nonzero $v\in M_z$, we have
\[
0\leq b_s[v]-z\|v\|_{\mathcal H}^2
<\langle K_sh,h\rangle-z^{1/p}\|h\|_2^2,
\]
where $h=J_zv$. Thus, for every nonzero $h\in J_z(M_z)$,
\begin{equation}\label{eq:positive}
	\langle K_sh,h\rangle>z^{1/p}\|h\|_2^2.
\end{equation}
Let $E_z$ be the subspace spanned by the eigenfunctions of $K_s$
corresponding to eigenvalues strictly greater than $z^{1/p}$.
Since $K_s$ is compact, $E_z$ is finite dimensional.
If $\dim J_z(M_z)>\dim E_z$, there would exist a nonzero
$h\in J_z(M_z)$ orthogonal to $E_z$. By the min--max principle, we would then have
\[
\langle K_sh,h\rangle\leq z^{1/p}\|h\|_2^2,
\]
contradicting \eqref{eq:positive}. Therefore, we have $\dim J_z(M_z)\leq\dim E_z$. Since $J_z$ is linear and
injective, we conclude that
\begin{equation}
	\dim M_z=\dim J_z(M_z)
	\leq\dim E_z
	=\#\{k:\mu_k>z^{1/p}\}<\infty.
\end{equation}
Consequently, for every $z>0$, the spectrum of $B_s$ in
$[z,\infty)$ consists of finitely many eigenvalues of finite
multiplicity. This proves that the positive spectrum of $B_s$
is discrete.

Taking $z=\beta_j$, we obtain
\[
j\leq\dim M_{\beta_j}
=\#\{k:\beta_k\geq\beta_j\}
\leq\#\{k:\mu_k>\beta_j^{1/p}\}.
\]
It follows that $\mu_j>\beta_j^{1/p}$, which proves
\eqref{eq:individual}. Summing over all positive eigenvalues
of $B_s$, we obtain
\[
T_n(s)=\operatorname{Tr}((B_s)_+)
=\sum_j\beta_j
<\sum_j\mu_j^p
=\operatorname{Tr}(K_s^p)<\infty,
\]
where the finiteness follows from the fact that $K_s$ is
of trace class and $p>1$.
If $B_s$ has no positive eigenvalues, then $T_n(s)=0$,
while $\operatorname{Tr}(K_s^p)>0$ since $K_s$ is nonzero
and nonnegative. Thus the strict trace inequality also
holds in this case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $A=Q_s^{1/2}W^{-1/2}$. Since $K_s=A^*A$, it follows
from the definition of the Schatten norm that
\[
\operatorname{Tr}(K_s^p)
=\operatorname{Tr}((A^*A)^p)
=\|A\|_{\mathfrak S_{2p}}^{2p}.
\]
Taking
\[
g_s(\eta)=(s^2-\eta^2)_+^{1/2},
\qquad h_s(t)=W(t)^{-1/2},
\]
we have $A=g_s(D)h_s(t)$. Both functions belong to $L^{2p}(\mathbb R)$ since they are bounded and square integrable. Applying the Kato--Seiler--Simon
inequality recalled in Section~2 with $q=2p=d+1\geq2$,
we obtain
\begin{equation}\label{eq:kss}
	\begin{aligned}
		T_n(s)
		<\operatorname{Tr}(K_s^p)
		=\|Q_s^{1/2}W^{-1/2}\|_{\mathfrak S_{2p}}^{2p}
		\leq\frac{1}{2\pi}
		\int_{\mathbb R}(s^2-\eta^2)_+^p\,\mathrm d\eta
		\int_{\mathbb R}W(t)^{-p}\,\mathrm dt.
	\end{aligned}
\end{equation}

By direct calculation, we obtain
\[
 \int_{\mathbb R} W^{-p}\,\mathrm dt
 =\frac1{n+2}\int_0^\infty\frac{u^{n/2-1}}{(1+u)^{1+n/2}}\,\mathrm du
 =\frac{2}{n(n+2)}.
\]
On the other hand, using polar coordinates, we have, for every
$a\geq0$,
\[
\begin{aligned}
	\int_{\mathbb R^n}(a-|\xi|^2)_+\,\mathrm d\xi
	=|\mathbb S^{n-1}|
	\int_0^{\sqrt a}(a-r^2)r^{n-1}\,\mathrm dr
	=\frac{2|\mathbb S^{n-1}|}{n(n+2)}a^{1+n/2}.
\end{aligned}
\]
Since $p=1+n/2$, taking $a=(s^2-\eta^2)_+$ and combining
Lemma~\ref{lem:reduction} with \eqref{eq:kss}, we obtain
\[
\begin{aligned}
	R_\Omega(\rho^2+s^2)
	&<\frac{V}{(2\pi)^d}
	\frac{2|\mathbb S^{n-1}|}{n(n+2)}
	\int_{\mathbb R}(s^2-\eta^2)_+^{1+n/2}\,\mathrm d\eta\\
	&=\frac{V}{(2\pi)^d}
	\int_{\mathbb R}\int_{\mathbb R^n}
	(s^2-\eta^2-|\xi|^2)_+
	\,\mathrm d\xi\,\mathrm d\eta\\
	&=\frac{V}{(2\pi)^d}
	\int_{\mathbb R^d}(s^2-|\zeta|^2)_+\,\mathrm d\zeta\\
	&=L^{\mathrm{cl}}_{1,d}Vs^{d+2}.
\end{aligned}
\]
Here the second equality follows
by setting $\zeta=(\xi,\eta)\in\mathbb R^d$. The third equality follows by direct computation. This proves \eqref{eq:riesz} for $\kappa=1$ and hence, by scaling, for every $\kappa>0$. For every $s>0$, by the definition of the Riesz mean
and \eqref{eq:riesz}, we have
\[
\begin{aligned}
	\sum_{j=1}^m\lambda_j(\Omega)
	\geq m(\rho_{d,\kappa}^2+s^2)
	-R_\Omega(\rho_{d,\kappa}^2+s^2)
	>m\rho_{d,\kappa}^2+ms^2
	-L^{\mathrm{cl}}_{1,d}Vs^{d+2}.
\end{aligned}
\]
We regard the right-hand side as a function of $s$. By differentiation, we find that the maximum is attained at
\[
s=2\pi\left(\frac{m}{\omega_d V}\right)^{1/d}.
\]
Substituting this value into the above inequality yields
\eqref{eq:sum}. The optimality of both the leading coefficient and the spectral
shift in \eqref{eq:sum} follows from the corresponding result
for geodesic balls established in \cite[Corollary~3.3]{DZ}.
\end{proof}

The following corollary extends the sharp Berezin--Li--Yau
inequality to Riesz means of order $\gamma>1$.
\begin{corollary}\label{cor:higher}
For $\Omega$ as in Theorem~\ref{thm:main}, $\gamma>1$ and $s>0$,
\[
 \sum_{j\ge1}(\rho_{d,\kappa}^2+s^2-\lambda_j(\Omega))_+^\gamma
 <\frac{\Gamma(\gamma+1)}{(4\pi)^{d/2}\Gamma(\gamma+1+d/2)}
 V s^{2\gamma+d}.
\]
\end{corollary}
\begin{proof}
	Following Aizenman and Lieb \cite{AL}, we use the identity
	\[
	(s^2-a)_+^\gamma
	=\gamma(\gamma-1)\int_0^{s^2}
	(s^2-t)^{\gamma-2}(t-a)_+\,\mathrm dt,
	\]
	which holds for every $a\geq0$ and $\gamma>1$ by integration
	by parts. Taking $a=\lambda_j(\Omega)-\rho_{d,\kappa}^2$
	and summing over $j$, we obtain from \eqref{eq:riesz} that
	\[
	\begin{aligned}
		\sum_{j\geq1}
		(\rho_{d,\kappa}^2+s^2-\lambda_j(\Omega))_+^\gamma
		&=\gamma(\gamma-1)\int_0^{s^2}
		(s^2-t)^{\gamma-2}
		R_\Omega(\rho_{d,\kappa}^2+t)\,\mathrm dt\\
		&<\gamma(\gamma-1)L^{\mathrm{cl}}_{1,d}V
		\int_0^{s^2}(s^2-t)^{\gamma-2}t^{1+d/2}\,\mathrm dt\\
		&=\gamma(\gamma-1)L^{\mathrm{cl}}_{1,d}V
		B\left(2+\frac d2,\gamma-1\right)s^{2\gamma+d}\\
		&=\frac{\Gamma(\gamma+1)}
		{(4\pi)^{d/2}\Gamma(\gamma+1+d/2)}
		Vs^{2\gamma+d},
	\end{aligned}
	\]
	where the second equality follows from the change of variables
	$t=s^2r$ and the definition of the Beta function.
\end{proof}
\begin{remark}
	A natural question is whether the inequality in the above
	corollary remains valid for $0<\gamma<1$ with the corresponding
semiclassical constant for each order.
If this holds for all $0<\gamma<1$, letting $\gamma\rightarrow0$
gives the conjectured bound for the number of eigenvalues strictly
below $\rho_{d,\kappa}^2+s^2$. Applying this bound at $s+\varepsilon$
and letting $\varepsilon\rightarrow0$ yields Conjecture~1 with our
convention for $N_\Omega$.
	It would also be interesting to investigate whether the
	Berezin--Li--Yau inequality can be improved by adding a
	remainder term involving the geometry of the domain.
\end{remark}

\bigskip
\noindent\textbf{Conflict of interest and data availability statements.}
\par\medskip
\indent The authors declare no conflict of interest, and no data were
generated or analyzed in this study.

\medskip
\noindent\textbf{Declaration of AI use.}
\par\medskip
\indent The authors used ChatGPT (OpenAI) to explore possible approaches to the proof, assist with mathematical derivations, verify calculations, and improve the presentation of the manuscript. The authors have reviewed the arguments and take full responsibility for the mathematical results and the final content.


\small
\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\bibitem{AL}
M. Aizenman and E. H. Lieb,
On semi-classical bounds for eigenvalues of Schr\"odinger operators,
\emph{Phys. Lett. A} \textbf{66} (1978), 427--429.

\bibitem{Berezin}
F. A. Berezin, Covariant and contravariant symbols of operators,
\emph{Math. USSR-Izv.} \textbf{6} (1972), 1117--1151.

\bibitem{DZ}
G. Dai and L. Zhao,
P\'olya's conjecture for hyperbolic balls and Berezin--Li--Yau type
inequalities, \href{https://arxiv.org/abs/2611.13910}{arXiv:2611.13910} (2026).

\bibitem{FLPS}
N. Filonov, M. Levitin, I. Polterovich and D. A. Sher,
P\'olya's conjecture for Euclidean balls,
\emph{Invent. Math.} \textbf{234} (2023), 129--169.

\bibitem{FLPS2025}
N. Filonov, M. Levitin, I. Polterovich and D. A. Sher,
P\'olya's conjecture for Dirichlet eigenvalues of annuli,
\href{https://arxiv.org/abs/2505.21737}{arXiv:2505.21737} (2025).

\bibitem{FLLS}
R. L. Frank, M. Lewin, E. H. Lieb and R. Seiringer,
Strichartz inequality for orthonormal functions,
\emph{J. Eur. Math. Soc.} \textbf{16} (2014), 1507--1526.

\bibitem{HW}
X. He and Z. Wang,
P\'olya's conjecture for thin products,
\href{https://arxiv.org/abs/2402.12093}{arXiv:2402.12093} (2024).

\bibitem{ILW}
A. Ilyin, A. Laptev and T. Weinmann,
Lieb--Thirring inequalities on manifolds with constant negative curvature,
\emph{J. Geom. Anal.} \textbf{34} (2024), article 62.

\bibitem{JL}
R. Jiang and F. Lin,
P\'olya's conjecture up to $\epsilon$-loss and quantitative
estimates for the remainder of Weyl's law,
\href{https://arxiv.org/abs/2507.04307}{arXiv:2507.04307} (2025).

\bibitem{Kato}
T. Kato,
\emph{Perturbation Theory for Linear Operators},
2nd ed., Springer-Verlag, Berlin, 1976.

\bibitem{Kellner}
R. Kellner,
On a theorem of P\'olya,
\emph{Amer. Math. Monthly} \textbf{73} (1966), 856--858.

\bibitem{Laptev1997}
A. Laptev,
Dirichlet and Neumann eigenvalue problems on domains in
Euclidean spaces,
\emph{J. Funct. Anal.} \textbf{151} (1997), 531--545.

\bibitem{Laptev}
A. Laptev,
\href{https://www.math.ucla.edu/~hitrik/ari_slides.pdf}{Spectral inequalities
for Schr\"odinger operators on manifolds with constant curvature},
lecture slides, Workshop on Microlocal Analysis and Mathematical Physics,
Lund, 19--21 September 2023.

\bibitem{LY}
P. Li and S.-T. Yau, On the Schr\"odinger equation and the eigenvalue problem,
\emph{Comm. Math. Phys.} \textbf{88} (1983), 309--318.

\bibitem{Polya}
G. P\'olya, On the eigenvalues of vibrating membranes,
\emph{Proc. London Math. Soc.} (3) \textbf{11} (1961), 419--433.

\bibitem{TW}
Q. Tang and Z. Wang, Strict Dirichlet P\'olya inequality for simply
connected planar domains,
\href{https://arxiv.org/abs/2610.13139}{arXiv:2610.13139} (2026).

\bibitem{Teschl}
G. Teschl,
\emph{Mathematical Methods in Quantum Mechanics: With Applications
to Schr\"odinger Operators}, Graduate Studies in Mathematics,
vol.~99, American Mathematical Society, Providence, RI, 2009.

\bibitem{Weyl}
H. Weyl, \"Uber die asymptotische Verteilung der Eigenwerte,
\emph{Nachr. Ges. Wiss. G\"ottingen Math.-Phys. Kl.} (1911), 110--117.
\end{thebibliography}
\end{document}